\documentclass{amsart}
\usepackage{amsfonts, amsmath, amssymb}
\usepackage[norelsize]{algorithm2e}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Del}{\operatorname{Del}}

\newcommand{\relint}{\operatorname{relint}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}

\begin{document}

\author{Mathieu Dutour Sikiri\'c}
\address{Mathieu Dutour Sikiri\'c, MSM programming, Karlovacka cesta 28B, 10452 Klinca selo}
\email{mathieu.dutour@gmail.com}

\title{Algorithms for computing iso-Delaunay domains}

\date{}

\begin{abstract}
For a linear space \(T\) of quadratic forms, we describe an algorithm
enumerating the iso-Delaunay domains of \(T\), and a randomized search for an
iso-Delaunay domain all of whose extreme rays are positive definite.  For the
quadratic forms in six variables, the search finds \(1472\) pairwise
inequivalent \(L\)-type domains all of whose extreme rays are positive
definite, the smallest having \(24\) facets and \(47\) extreme rays.  No such
domain exists in dimension \(2\leq n\leq 5\).
\end{abstract}

\maketitle

\section{Introduction}

Let \(T\) be a linear space of symmetric \(n\times n\) matrices containing a
positive definite one.  The positive definite forms of \(T\) that have the
same Delaunay tessellation form a relatively open polyhedral cone, an
iso-Delaunay domain, also called a \(T\)-secondary cone
\cite{DutourSikiriSchurmannVallentin2008}.  For \(T=\Sym_n(\RR)\) these are
the \(L\)-type domains of Voronoi's second reduction theory
\cite{Voronoi1908}, and each full-dimensional one determines a combinatorial
type of primitive parallelohedra.

Several programs enumerate iso-Delaunay domains.  Some treat only the full
space \(T=\Sym_n(\RR)\): the secondary cone cruiser \texttt{scc} of
Sch\"urmann and Vallentin \cite{SchurmannVallentinSCC}, which was one of the
implementations used for the complete classification in dimension \(5\)
\cite{DutourSikiricGarberSchurmannWaldmann2016}, and the program of Baburin
and Engel, who found \(567\,613\,632\) combinatorial types of primitive
parallelohedra in dimension \(6\), a lower bound since their enumeration is
not complete \cite{BaburinEngel2013}.  Others
treat a general \(T\)-space: the GAP package \texttt{polyhedral}
\cite{DutourSikiricGAPpolyhedral} and its C++ version
\cite{DutourSikiricPolyhedralCommon}, which is the one described and used
here, and the Julia code of Miebach \cite{Miebach2025}, who used it for the
sphere coverings of Eisenstein, Gaussian and Hurwitzian lattices.

We consider the following question: is there a full-dimensional iso-Delaunay
domain all of whose extreme rays are positive definite forms?  The extreme
rays of the \(L\)-type domains include the rigid forms, whose \(L\)-type
domain is a single ray, and the question was raised in the study of the
six-dimensional rigid forms \cite{DutourVallentin2005}.  In the
classical case \(T=\Sym_n(\RR)\) the extreme rays of an \(L\)-type domain often
include forms of rank \(1\), and for \(2\leq n\leq 5\) every full-dimensional
domain has such a ray.  We show that the answer is positive for \(n=6\).

\begin{theorem}
There exist \(L\)-type domains of positive definite quadratic forms in six
variables, of dimension \(21\), all of whose extreme rays are positive
definite.
\end{theorem}

In Section~\ref{sec:enum} we describe the enumeration of the iso-Delaunay
domains of a space \(T\), together with a canonical interior point of a
polyhedral cone, which is of independent interest.  Section~\ref{sec:tests}
gives test cases for the enumeration, over the Hermitian forms of imaginary
quadratic rings.  In Section~\ref{sec:search} we describe a randomized search
for a domain all of whose extreme rays have full rank, and in
Section~\ref{sec:dim6} we report its outcome for \(n=6\): \(1472\)
pairwise inequivalent such domains.

\section{Enumeration of iso-Delaunay domains}\label{sec:enum}

\subsection{The input space}

Let \(T \subset \Sym_n(\RR)\) be the rational linear space of symmetric
matrices under consideration.  We use its saturated integral matrix lattice
\begin{equation}
  T_{\ZZ}=T\cap\Sym_n(\ZZ)
\end{equation}
and assume that it spans \(T\) over \(\RR\).  Fix a \(\ZZ\)-basis
\(B_1,\ldots,B_m\) of \(T_{\ZZ}\), and write
\(\ell_u(x)=x^{t}B_u x\).  Thus the integral coordinate vectors are exactly
the integral matrices in \(T\).  A point
\(q=(q_1,\ldots,q_m)\in\RR^m\) represents the Gram matrix
\begin{equation}
  Q(q)=\sum_{u=1}^{m} q_u B_u .
\end{equation}
The enumeration is performed inside the positive definite part of \(T\).  A
domain is represented by a Delaunay tessellation \(\Del(Q)\), an interior Gram
matrix \(Q\), and an invariant short-vector family used for equivalence tests.

\begin{definition}
An iso-Delaunay domain in \(T\) is the relatively open cone of all
positive-definite forms \(Q\in T\) that have a fixed Delaunay tessellation.
Its closure is a rational polyhedral cone in \(T\).
\end{definition}

In particular, if \(U\in\GL_n(\ZZ)\) preserves \(T\), then
\(Q\mapsto U^tQU\) preserves \(T_{\ZZ}\).  Its induced matrix in the above
\(T\)-coordinates therefore belongs to \(\GL_m(\ZZ)\).  We write
\(\GL(T_{\ZZ})\) for the group of these induced matrices.  This integral
coordinate structure is also used in the enumeration of \(T\)-perfect forms
\cite{Schuermann2009}.

The algorithm follows the \(T\)-secondary-cone theory of
\cite{DutourSikiriSchurmannVallentin2008}, itself a generalization of
Voronoi's reduction theory \cite{Voronoi1908}.  The finite object that is
enumerated is not the full infinite tessellation of \(\RR^n\), but a list of
orbits of Delaunay polytopes together with facet adjacencies and stabilizer
groups.

\begin{remark}\label{rem:non_simplicial}
For \(T=\Sym_n(\RR)\) the Delaunay tessellation of a form in a
full-dimensional iso-Delaunay domain is a triangulation.  For a general
\(T\)-space this is no longer true: the Delaunay polytopes of a generic form of
\(T\) need not be simplices.  What characterizes the forms of a
full-dimensional domain is that no Delaunay polytope imposes a nonzero linear
equality on \(T\); see \eqref{eq:wall_inequality} below and
Section~\ref{sec:initial}.
\end{remark}

\subsection{Linear inequalities from one Delaunay wall}

The fundamental local computation is the construction of the wall inequality
associated with a Delaunay polytope \(P\) and a neighbouring Delaunay polytope
\(P'\).  Let \(v_1,\ldots,v_s\in\ZZ^n\) be the vertices of \(P\), and choose
an affine basis \(v_{i_0},\ldots,v_{i_n}\) of \(P\).  For a test vertex \(w\),
write \(w\) as an affine combination of this basis, that is,
\begin{equation}\label{eq:affine_combination}
  \sum_{k=0}^{n}\lambda_k = 1,\qquad
  w = \sum_{k=0}^{n}\lambda_k v_{i_k}.
\end{equation}
Here ``affine basis'' means only that the \(n+1\) selected vertices are
affinely independent, so the coefficients \(\lambda_k\) are real and uniquely
determined.  This differs from the terminology of Deza and Laurent
\cite{DezaLaurent1997}, where an affine basis of a lattice polytope is required
to give integral affine coefficients for every vertex of the polytope.  That
stronger condition cannot be imposed here: there exist Delaunay polytopes
having no affine basis in the integral sense
\cite{DutourSikiricGrishukhin2007}.
Then the Delaunay condition that \(w\) is outside or on the circumsphere of
the basis is the linear condition
\begin{equation}\label{eq:wall_inequality}
  \sum_{u=1}^{m} q_u
  \left(
    \ell_u(w) - \sum_{k=0}^{n}\lambda_k \ell_u(v_{i_k})
  \right) \geq 0 .
\end{equation}
When \(w\) is itself a vertex of \(P\) the left-hand side must vanish, which
is a linear equality on \(T\); this linear form is nonzero exactly when \(P\)
cannot remain a Delaunay polytope on an open subset of \(T\).

For an actual facet adjacency \(P,P'\), any vertex of \(P'\setminus P\) gives
the same inequality up to a positive scalar factor.  The scalar is
canonicalized by taking the unique primitive integral vector of the ray, which
is possible since the coefficients of \eqref{eq:wall_inequality} are rational.
All Delaunay-adjacency records producing that same wall are grouped together.

For a Delaunay tessellation \(D\), one loops over all orbits of Delaunay
polytopes and over all their facet adjacencies.  This gives
\begin{equation}
  a_1(q)\geq 0,\ldots,a_N(q)\geq 0,
\end{equation}
the full half-space description of the closure of the iso-Delaunay domain.
Redundant inequalities are then removed, leaving the irredundant wall
description used for adjacency.  This redundancy removal is carried out by
Clarkson's output-sensitive redundancy algorithm \cite{Clarkson1994}.  The
implementation is the one of \cite{DutourSikiricPolyhedralCommon}: it is built
on an exact fraction-free simplex method, whose first phase is run in
floating-point arithmetic and its terminal basis then certified, or repaired,
in exact arithmetic, and it warm-starts the successive linear programs of
Clarkson's algorithm.  The same exact simplex method solves the linear programs
of Algorithm~\ref{Algo_GeomInterior}.

\begin{algorithm}
\KwData{A Delaunay tessellation \(D\) represented by orbit representatives of
Delaunay polytopes and their facet adjacencies; a basis
\(B_1,\ldots,B_m\) of \(T_{\ZZ}\)}
\KwResult{The irredundant wall inequalities of the iso-Delaunay cone of \(D\)}
${\mathcal A}\leftarrow \emptyset$.\\
\For{each orbit representative \(P\) of a Delaunay polytope of \(D\)}{
  choose an affine basis \(v_{i_0},\ldots,v_{i_n}\) of \(P\).\\
  \For{each facet-neighbour \(P'\) of \(P\)}{
    choose a vertex \(w\in P'\setminus P\).\\
    compute \(\lambda_0,\ldots,\lambda_n\) from
    \eqref{eq:affine_combination}.\\
    \(a(q)\leftarrow\) the linear form occurring in
    \eqref{eq:wall_inequality}.\\
    replace \(a\) by its primitive integral positive multiple.\\
    append to \(a\) the adjacency record \((P,P')\).\\
    ${\mathcal A}\leftarrow {\mathcal A}\cup\{a\}$, merging equal canonical
    inequalities and their adjacency records.\\
  }
}
remove redundant inequalities from \({\mathcal A}\) by Clarkson's algorithm.\\
\KwRet{\({\mathcal A}\)}
\caption{Wall inequalities of an iso-Delaunay cone}
\label{Algo_WallInequalities}
\end{algorithm}

\subsection{A canonical interior point of a polyhedral cone}\label{sec:interior}

The enumeration needs a representative point in the interior of each
iso-Delaunay domain.  The construction of this point is not specific to
iso-Delaunay domains.  It applies to any pointed rational polyhedral cone and
gives a canonical representative whenever such cones are classified up to the
action of an arithmetic group, for instance the perfect domains of Voronoi's
algorithm \cite{Voronoi1908,Schuermann2009} as well as the iso-Delaunay
domains considered here.  We therefore state it in this generality, and
return to iso-Delaunay domains at the end of this section.

Let
\begin{equation}
  C=\{q\in\RR^m : a_i(q)\geq 0,\ 1\leq i\leq N\}
\end{equation}
be a full-dimensional pointed polyhedral cone in \(\RR^m\) with rational
facets.  We take for \(a_1,\ldots,a_N\) the facet-defining inequalities of
\(C\), each normalized to be primitive integral: \(a_i(q)=\langle
\alpha_i,q\rangle\) with \(\alpha_i\in\ZZ^m\) having coprime coordinates.
This list is determined by \(C\) up to order.  The goal is to choose a point
\(p(C)\) in the interior of \(C\) such that
\begin{enumerate}[label=(\roman*)]
  \item \(p(C)\) depends only on \(C\), and not on the order of the
        inequalities;
  \item \(p(A\,C)=A\,p(C)\) for every \(A\in\GL_m(\ZZ)\).
\end{enumerate}
In particular \(p(C)\) is fixed by the stabilizer of \(C\) in
\(\GL_m(\ZZ)\).  A generic linear program would find an interior point, but
the result would depend on accidental choices in the linear program.

\paragraph{The first linear program.}
The first step fixes the scale of the cone by working on the affine section
\begin{equation}
  S=\{q\in\RR^m : a_i(q)\geq 1 \text{ for all } i\}.
\end{equation}
On this section minimize the symmetric objective
\begin{equation}\label{eq:sym_objective}
  \sum_{i=1}^{N} (a_i(q)-1),
\end{equation}
which is the sum of all inequalities and is therefore independent of their
order.  The linear program is bounded and its optimal face
\begin{equation}
  F=\left\{q\in S : \sum_i(a_i(q)-1)=\mu\right\},
\end{equation}
where \(\mu\geq 0\) is the optimal value, is a polytope.  Indeed, the linear
form \(\sum_i a_i\) is positive on \(C\setminus\{0\}\): if it vanishes at
\(q\in C\) then every \(a_i(q)\) vanishes, and \(q=0\) since \(C\) is
pointed.  If \(F\) is a single point, that point is returned.  It lies in the
interior of \(C\), since \(a_i(q)\geq 1>0\) for every \(i\).

\paragraph{The degenerate case.}
The recursion is cleanest in homogeneous coordinates, and this is how it is
implemented.  Put \(\hat q=(t,q)\in\RR^{1+m}\) and consider the cone
\begin{equation}
  K=\{(t,q) : a_i(q)-t\geq 0,\ 1\leq i\leq N\},
\end{equation}
whose section \(t=1\) is \(S\).  The optimal value defines the hyperplane
\begin{equation}
  H=\left\{(t,q) : \sum_{i=1}^N a_i(q)-(N+\mu)t=0\right\},
\end{equation}
whose section \(t=1\) is the affine span of the optimal objective level.
Inside the linear space \(H\), some of the inequalities \(a_i(q)-t\geq 0\)
are equalities on all of \(K\cap H\).  Let \(W\subseteq H\) be the linear
space they define and let \(I\) be the set of the remaining inequalities,
those that are not identically zero on \(W\).  Then \(K\cap W\) is a
full-dimensional cone of \(W\) described by the inequalities in \(I\), and
its section \(t=1\) is \(F\).

\begin{lemma}\label{lem:positive_t}
If \(F\) is not a single point, then \(\mu>0\) and \(t>0\) on
\((K\cap W)\setminus\{0\}\).
\end{lemma}

\begin{proof}
If \(\mu=0\), the optimum is attained exactly at the points with
\(a_i(q)=1\) for all \(i\).  Two distinct such points differ by a nonzero
\(d\) with \(a_i(d)=0\) for all \(i\), which contradicts the pointedness of
\(C\).  Hence \(\mu>0\).  For \((t,q)\in K\cap H\), summing the inequalities
\(a_i(q)\geq t\) gives \((N+\mu)t=\sum_i a_i(q)\geq Nt\), that is
\(\mu t\geq 0\), so \(t\geq 0\).  If \(t=0\), then every \(a_i(q)\geq 0\)
and \(\sum_i a_i(q)=0\), so \(q=0\) as above.
\end{proof}

The construction is now applied recursively to the cone \(K\cap W\) of \(W\),
in coordinates of \(W\).  By Lemma~\ref{lem:positive_t} this cone is pointed
and the point \((t_0,q_0)\) returned by the recursion has \(t_0>0\); the
algorithm returns \(q_0/t_0\).  This is a point of the relative interior of
\(F\), hence an interior point of \(C\).  The recursion terminates since
\(\dim W<\dim H<1+m\).  Indeed the objective is not constant on \(S\), which
contains \(q+\lambda q'\) for \(q\in S\), \(q'\) in the interior of \(C\) and
\(\lambda\geq 0\); hence \(F\) is a proper face of \(S\), at least one
inequality \(a_i(q)\geq 1\) is tight on \(F\), and the corresponding
inequality \(a_i(q)-t\geq 0\) is an equality on \(K\cap H\).

\paragraph{Equivariance.}
This construction uses only linear programming and linear algebra; no full
dual-description computation is needed.  Permuting the inequalities does not
change the point.  The recursion only uses the restrictions of the forms
\(a_i(q)-t\) to \(W\), which do not depend on the basis chosen for \(W\).  Let
\(A\in\GL_m(\ZZ)\) act on coordinates by \(q\mapsto Aq\).  The facet
inequalities of \(A\,C\) are the forms \(a_i\circ A^{-1}\), and since
\(A^{-1}\) is an integral unimodular matrix these are again primitive
integral.  Hence the normalized inequalities of \(A\,C\) are exactly the
transforms of those of \(C\), each step above commutes with \(A\), and
\(p(A\,C)=A\,p(C)\).  Equivariance does not hold for an arbitrary linear
change of coordinates, nor for an individual rescaling of the inequalities,
because the primitive normalization depends on the lattice \(\ZZ^m\).  The
lattice must therefore be fixed before the point is computed.

\begin{algorithm}
\KwData{A full-dimensional pointed cone \(C=\{q\in\RR^m:a_i(q)\geq 0\}\),
given by its facet inequalities \(a_i\), each primitive integral}
\KwResult{A point \(p(C)\) in the interior of \(C\), equivariant under
\(\GL_m(\ZZ)\)}
Solve the linear program minimizing \(\sum_i(a_i(q)-1)\) subject to
\(a_i(q)\geq 1\); let \(\mu\) be the optimal value and \(q^*\) a solution.\\
\If{the optimal face is the single point \(q^*\)}{
  \KwRet{\(q^*\)}
}
\(K\leftarrow\{(t,q):a_i(q)-t\geq 0\}\),
\(H\leftarrow\{(t,q):\sum_i a_i(q)-(N+\mu)t=0\}\).\\
\(W\leftarrow\) the subspace of \(H\) cut out by the inequalities that are
equalities on \(K\cap H\).\\
Express the inequalities that are not identically zero on \(W\) in a basis of
\(W\).\\
\((t_0,q_0)\leftarrow\) result of Algorithm~\ref{Algo_GeomInterior} applied
to this cone of \(W\), mapped back to \(\RR^{1+m}\).\\
\KwRet{\(q_0/t_0\)}
\caption{Geometrically unique interior point}
\label{Algo_GeomInterior}
\end{algorithm}

The point of this canonical choice is the following statement, which reduces
the equivalence of cones to the equivalence of points.

\begin{lemma}\label{lem:canonical_equivalence}
Let \(\Gamma\subseteq\GL_m(\ZZ)\) be a group and let \(\mathcal{F}\) be a
\(\Gamma\)-invariant family of full-dimensional pointed rational polyhedral
cones in \(\RR^m\) with pairwise disjoint interiors.  For \(C,C'\in
\mathcal{F}\), we have \(C'=A\,C\) for some \(A\in\Gamma\) if and only if
\(p(C')=A\,p(C)\) for some \(A\in\Gamma\).
\end{lemma}

\begin{proof}
If \(C'=A\,C\), then \(p(C')=A\,p(C)\) by equivariance.  Conversely, if
\(p(C')=A\,p(C)\), then this point lies in the interior of \(C'\) and in the
interior of \(A\,C\in\mathcal{F}\).  Since distinct cones of \(\mathcal{F}\)
have disjoint interiors, \(C'=A\,C\).
\end{proof}

\paragraph{Application to iso-Delaunay domains.}
In the coordinates \(q\) of the previous sections the lattice \(\ZZ^m\) is
\(T_{\ZZ}\), and \(\GL(T_{\ZZ})\) is a subgroup of \(\GL_m(\ZZ)\).  The closure
\(C\) of a full-dimensional iso-Delaunay domain is pointed, since it is
contained in the cone of positive semidefinite matrices, and its facet
inequalities are the primitive integral ones produced by
Algorithm~\ref{Algo_WallInequalities}.  We write \(Q_C\) for the Gram matrix
of the point \(p(C)\) and call it the interior form of the domain.  The
full-dimensional iso-Delaunay domains have pairwise disjoint interiors and are
permuted by \(\GL(T_{\ZZ})\).  Lemma~\ref{lem:canonical_equivalence} with
\(\Gamma=\GL(T_{\ZZ})\) therefore shows that two such domains are equivalent
if and only if their interior forms are; this is what makes the equivalence
test of Section~\ref{sec:equivalence} correct.

\subsection{Construction of an initial form}\label{sec:initial}

It remains to construct a form lying in a full-dimensional iso-Delaunay
domain.  This is done iteratively.  Fix a positive-definite matrix
\(Q_{\mathrm{ref}}\in T\).  Choose integral coefficients \(c_u\), form
\begin{equation}
  Q=\sum_{u=1}^{m}c_uB_u,
\end{equation}
and add sufficiently many copies of \(Q_{\mathrm{ref}}\) to make
\(Q\) positive definite.  If an arithmetic automorphism of \(Q\) does not fix
the \(T\)-space pointwise, discard \(Q\) and sample again.  The automorphisms
that fix \(T\) pointwise are automorphisms of every form of \(T\); a form with
more symmetry is special in \(T\), and discarding it is a cheap way to avoid
forms lying on walls.

The random generation starts with simple forms: the coefficients \(c_u\) are
sampled uniformly in \(\{-N,\ldots,N\}\), starting from \(N=2\).  If the
\(k\)-th candidate fails the tests below, \(N\) is increased by \(k\), so that
\(N=2+k(k+1)/2\) after \(k\) failures.  The precise rate of growth is not part
of the mathematical algorithm; its purpose is to explore low-complexity forms
first without restricting the search to a fixed finite set.

For a form passing this symmetry test, enumerate its Delaunay tessellation.
This enumeration may be stopped as soon as a Delaunay polytope imposes a
nonzero linear equality on \(T\).  Such an equality means that \(Q\) lies on a
proper iso-Delaunay wall rather than in a full-dimensional domain.

Once a tessellation \(D_0\) passes all tests, its wall inequalities are
computed and Algorithm~\ref{Algo_GeomInterior} supplies the distinguished
interior form \(Q_0\).  The iterative construction is summarized in
Algorithm~\ref{Algo_InitialIsoDelaunay}.

\paragraph{A prescribed common form.}
The enumeration may be restricted to the \emph{star} of a prescribed
positive-definite form \(G=Q_{\mathrm{common}}\in T\): the set of
full-dimensional iso-Delaunay domains whose closure contains \(G\).  This is
used when \(G\) lies on walls, for instance when \(G\) has a non-generic
Delaunay tessellation.  The seed must then be a domain of the star.  Since
the domains are cones, the form \(P+sG\) with \(P\) a generic form tends to
the ray of \(G\) as \(s\to\infty\), and lies in a domain of the star for \(s\)
large enough.  The algorithm therefore samples \(P\) as above, tests
\(Q=P+2^kG\) at the \(k\)-th attempt, and accepts a full-dimensional domain
only if \(G\) belongs to its closure, that is, if \(a(G)\geq 0\) for all its
wall inequalities \(a\).  This test is made once for the whole domain after
its Delaunay tessellation has been computed.

\begin{algorithm}
\KwData{The saturated \(T\)-space with basis \(B_1,\ldots,B_m\), a
positive-definite form \(Q_{\mathrm{ref}}\in T\), and optionally
a positive-definite form \(G=Q_{\mathrm{common}}\in T\)}
\KwResult{A Delaunay tessellation \(D_0\) of a full-dimensional
iso-Delaunay domain, whose closure contains \(G\) if \(G\) is given, and its
distinguished interior form \(Q_0\)}
\(k\leftarrow 0\), \(N\leftarrow 2\).\\
\While{no initial domain has been found}{
  Choose random integral coefficients \(c_1,\ldots,c_m\) in
  \(\{-N,\ldots,N\}\).\\
  \(Q\leftarrow\sum_{u=1}^{m}c_uB_u\).\\
  \While{\(Q\) is not positive definite}{
    \(Q\leftarrow Q+Q_{\mathrm{ref}}\).
  }
  \If{some arithmetic automorphism of \(Q\) does not fix \(T\) pointwise}{
    \(k\leftarrow k+1\), \(N\leftarrow N+k\), and continue with another
    sampled form.
  }
  \If{\(G\) is prescribed}{
    \(Q\leftarrow Q+2^kG\).
  }
  Enumerate the Delaunay tessellation \(D\) of \(Q\), stopping if a Delaunay
  polytope imposes a nonzero equality on \(T\).\\
  \If{the enumeration finishes without stopping}{
    \({\mathcal A}_0\leftarrow\) wall inequalities of \(D\) by
    Algorithm~\ref{Algo_WallInequalities}.\\
    \If{\(G\) is not prescribed, or \(a(G)\geq 0\) for all
    \(a\in{\mathcal A}_0\)}{
      \(Q_0\leftarrow\) result of Algorithm~\ref{Algo_GeomInterior} applied to
      \({\mathcal A}_0\).\\
      \KwRet{\((D,Q_0)\)}
    }
  }
  \(k\leftarrow k+1\), \(N\leftarrow N+k\).
}
\caption{Iterative construction of an initial iso-Delaunay domain}
\label{Algo_InitialIsoDelaunay}
\end{algorithm}

\subsection{Adjacent domains and flips}

The adjacency graph of iso-Delaunay domains is obtained by crossing
irredundant walls of the current cone.  For each orbit representative of an
irredundant inequality, the algorithm first computes a point in the relative
interior of the corresponding facet.  If this point does not represent a
positive-definite matrix, the wall belongs to the boundary of the positive
definite cone and no adjacent iso-Delaunay domain is produced.  Otherwise the
wall is crossed by a \(T\)-flip.  Testing a single point is enough by the
following remark.

\begin{remark}\label{rem:facet_pd}
Let \(X\) be a convex subset of the cone of positive semidefinite matrices.
All the points of the relative interior of \(X\) lie in the relative interior
of the same face of that cone, and the faces of the positive semidefinite
cone are determined by the kernel.  Hence all the points of \(\relint X\)
have the same rank.  Applied to a facet of an iso-Delaunay cone, either every
point of its relative interior is positive definite, or the facet lies in the
boundary of the positive semidefinite cone.
\end{remark}

When a common form \(G\) is prescribed, a wall is crossed only if \(G\) lies
on it, that is, if its inequality vanishes at \(G\).  Crossing a wall not
containing \(G\) would leave the star of \(G\).  Because \(G\) is positive
definite, the domains of the star form a complete fan around the ray of \(G\)
modulo the line \(\RR G\), since the iso-Delaunay domains form a locally
finite decomposition of the positive definite cone
\cite{DutourSikiriSchurmannVallentin2008}, and any two of them are therefore
connected by a sequence of crossings of walls containing \(G\).

The flip uses the adjacency records stored with the wall inequality to identify
all Delaunay polytopes that meet at the wall.  These polytopes form
repartitioning polytopes.  The repartitioning construction lifts vertices by
the height \(x^tQx\) for an interior form \(Q\) of the old domain.  Its facets
split into three classes:
\begin{itemize}[leftmargin=2em]
  \item lower facets, which are the old Delaunay polytopes;
  \item higher facets, which become the new Delaunay polytopes after crossing
        the wall;
  \item barrel facets, which transmit adjacencies between neighbouring
        repartitioning polytopes.
\end{itemize}
After the higher facets have been identified modulo the local symmetry group,
one reconstructs the whole finite orbit description of the new Delaunay
tessellation and recomputes its facet adjacencies.  All the flips across the
walls of one domain start from the same tessellation \(D\), so the data
depending only on \(D\), such as the stabilizers of its Delaunay polytopes,
are computed once and shared by these flips.

\begin{algorithm}
\KwData{An iso-Delaunay domain \(C\), represented by its Delaunay tessellation
\(D\), an interior form \(Q\), and the wall inequalities of \(C\); a set
\({\mathcal K}\) of walls of \(C\) whose adjacent domain is already known;
optionally a common form \(G\)}
\KwResult{The list of positive-definite iso-Delaunay domains adjacent to \(C\),
one for each orbit of walls of \(C\) under its stabilizer that meets no wall
of \({\mathcal K}\)}
\({\mathcal N}\leftarrow\emptyset\).\\
Compute the stabilizer of \(C\) in the arithmetic group preserving \(T\).\\
Compute orbit representatives of the irredundant walls of \(C\), taking the
walls of \({\mathcal K}\) as the representatives of their orbits.\\
\For{each wall representative \(F\notin{\mathcal K}\), with inequality
\(a_F\)}{
  compute a point \(q_F\) in the relative interior of \(F\).\\
  \If{\(Q(q_F)\) is not positive definite}{
    continue to the next wall.
  }
  \If{\(G\) is prescribed and \(a_F(G)\neq 0\)}{
    continue to the next wall.
  }
  collect all Delaunay adjacencies producing the wall \(F\).\\
  construct the associated repartitioning polytopes.\\
  replace lower facets by higher facets, keeping barrel facets for adjacency
  matching.\\
  reconstruct the finite orbit description of the flipped Delaunay
  tessellation \(D'\).\\
  compute an interior form \(Q'\) of the cone of \(D'\) by
  Algorithm~\ref{Algo_GeomInterior}.\\
  \({\mathcal N}\leftarrow{\mathcal N}\cup\{(D',Q')\}\).
}
\KwRet{\({\mathcal N}\)}
\caption{Adjacent iso-Delaunay domains}
\label{Algo_AdjacentIsoDelaunay}
\end{algorithm}

\subsection{Equivalence and graph traversal}\label{sec:equivalence}

Enumeration is a graph traversal in which each visited vertex is an
iso-Delaunay domain and each edge is a positive-definite wall crossing.  The
data required by this traversal are:
\begin{itemize}[leftmargin=2em]
  \item construction of one initial iso-Delaunay domain;
  \item computation of all adjacent domains by the wall-and-flip procedure
        above;
  \item computation of a fast invariant, for instance from an invariant
        short-vector family of the interior Gram matrix;
  \item an exact equivalence test between two domains, obtained by finding a
        \(T\)-space-preserving integral change of basis sending one interior
        Gram matrix and short-vector family to the other.  Because the matrix
        lattice \(T_{\ZZ}\) is saturated, the induced transformation matrix
        in the chosen \(T\)-coordinates is integral.  By
        Lemma~\ref{lem:canonical_equivalence}, comparing the interior Gram
        matrices produced by Algorithm~\ref{Algo_GeomInterior} decides the
        equivalence of the domains.
\end{itemize}
When a common form \(G\) is prescribed, the arithmetic group is replaced by
the stabilizer of \(G\) in it, so that the equivalences preserve the star of
\(G\).
The output of the traversal is therefore one representative for each
iso-Delaunay domain modulo the arithmetic group preserving the \(T\)-space.

\subsection{Enumeration algorithm}

The top-dimensional enumeration is obtained by putting the preceding
subroutines together.  Its structure is the usual adjacency enumeration:
maintain a queue of domains still to be processed, compute all neighbours of
one domain, and insert only those neighbours that are not equivalent to
previously found domains.

The adjacency relation is symmetric, and this saves flips.  Suppose that
crossing the wall \(F\) of \(C\), with inequality \(a_F\), gives a domain
\(C'\), and that \(C'=g\,C''\) for a domain \(C''\) of the queue and an
element \(g\) of the arithmetic group.  Then \(C'\) has the wall \(F\), with
inequality \(-a_F\), and crossing it leads back to \(C\).  Hence the wall
\(g^{-1}F\) of \(C''\) leads to a domain equivalent to \(C\), which need not
be computed when \(C''\) is processed.  Such walls are recorded with the
domains of the queue and passed to Algorithm~\ref{Algo_AdjacentIsoDelaunay}.
In this way each orbit of walls is crossed from one side only, which roughly
halves the number of flips.

\begin{algorithm}
\KwData{A \(T\)-space with basis \(B_1,\ldots,B_m\), an arithmetic group
preserving \(T\), and optionally a common Gram matrix \(Q_{\mathrm{common}}\)}
\KwResult{A set \({\mathcal R}\) of inequivalent full-dimensional
iso-Delaunay domains in \(T\), restricted to the star of
\(Q_{\mathrm{common}}\) if it is given}
\((D_0,Q_0)\leftarrow\) result of
Algorithm~\ref{Algo_InitialIsoDelaunay}.\\
\({\mathcal T}\leftarrow\{(D_0,Q_0)\}\), \({\mathcal R}\leftarrow\emptyset\),
\({\mathcal K}(D_0,Q_0)\leftarrow\emptyset\).\\
\While{\({\mathcal T}\neq\emptyset\)}{
  choose \(C=(D,Q)\in{\mathcal T}\).\\
  \({\mathcal T}\leftarrow{\mathcal T}\setminus\{C\}\).\\
  \({\mathcal R}\leftarrow{\mathcal R}\cup\{C\}\).\\
  \({\mathcal N}\leftarrow\) adjacent domains of \(C\) by
  Algorithm~\ref{Algo_AdjacentIsoDelaunay}, with the known walls
  \({\mathcal K}(C)\).\\
  \For{\(C'\in{\mathcal N}\), obtained by crossing the wall \(F\) of \(C\)}{
    \eIf{\(C'=g\,C''\) for some \(C''\in{\mathcal R}\cup{\mathcal T}\)}{
      \If{\(C''\in{\mathcal T}\)}{
        \({\mathcal K}(C'')\leftarrow{\mathcal K}(C'')\cup\{g^{-1}F\}\).
      }
    }{
      \({\mathcal T}\leftarrow{\mathcal T}\cup\{C'\}\),
      \({\mathcal K}(C')\leftarrow\{F\}\).
    }
  }
}
\KwRet{\({\mathcal R}\)}
\caption{Enumeration of full-dimensional iso-Delaunay domains}
\label{Algo_IsoDelaunayEnumeration}
\end{algorithm}

\section{Test cases: Hermitian forms over imaginary quadratic rings}
\label{sec:tests}

The enumeration of Section~\ref{sec:enum} applies to any \(T\)-space, and the
spaces of Hermitian forms over the ring of integers of an imaginary quadratic
field give test cases in which the arithmetic group is not \(\GL_n(\ZZ)\).
These spaces and their perfect forms are studied in
\cite{DutourSikiricGanglGunnellsHankeSchurmannYasaki2016}, whose model we
use.

\paragraph{The \(T\)-space.}
Let \(R=\ZZ[\alpha]\) be the ring of integers of an imaginary quadratic field,
with \(\alpha^2-s\alpha+p=0\), \(s\in\{0,1\}\); the Gaussian integers
\(\ZZ[i]\) have \((s,p)=(0,1)\) and the Eisenstein integers \((s,p)=(1,1)\).
We identify \(R^n\) with \(\ZZ^{2n}\) by writing \(x=a+\alpha b\) with
\(a,b\in\ZZ^n\).  A Hermitian form \(H\) on \(R^n\) defines the real quadratic
form \((a,b)\mapsto H(x,x)\) on \(\ZZ^{2n}\), and \(T\subset\Sym_{2n}(\RR)\)
is the space of these forms, of dimension \(n^2\); its explicit description
as a space of symmetric \(2n\times 2n\) matrices is given in
\cite[Section~6.1]{DutourSikiricGanglGunnellsHankeSchurmannYasaki2016}.  Let
\(M_\alpha\in\GL_{2n}(\ZZ)\) be the matrix of the multiplication by
\(\alpha\).  Since \(H(\alpha x,\alpha x)=p\,H(x,x)\), every \(A\in T\)
satisfies \(M_\alpha^tAM_\alpha=pA\).

\paragraph{The groups.}
The group \(\GL_n(R)\) is the group of the matrices of \(\GL_{2n}(\ZZ)\) that
commute with \(M_\alpha\); it preserves \(T\).  The Galois conjugation
\(\sigma\colon a+\alpha b\mapsto a+\bar\alpha b\) is also a matrix of
\(\GL_{2n}(\ZZ)\) preserving \(T\), which normalizes \(\GL_n(R)\), and we also
consider the group
\(K_n(R)=\GL_n(R)\cup\GL_n(R)\,\sigma\).  The stabilizers and the equivalences
of positive definite forms in \(\GL_n(R)\) are computed by the algorithm of
Plesken and Souvignier \cite{PleskenSouvignier1997} applied to the pair of
forms \(A\) and \(AM_\alpha\): an element of \(\GL_{2n}(\ZZ)\) preserving both
commutes with \(M_\alpha\).  The elements of the coset \(\GL_n(R)\,\sigma\) do
not commute with \(M_\alpha\) and are reduced to
\(\GL_n(R)\): the element \(g\sigma\) maps \(A_1\) to \(A_2\) if and only if
\(g\) maps \(\sigma A_1\sigma^t\) to \(A_2\).  The group \(K_n(R)\) can also be
obtained without this reduction, as the group of all the elements of
\(\GL_{2n}(\ZZ)\) preserving \(T\), and the two computations have to agree.

Table~\ref{tab:tests} gives the numbers of inequivalent full-dimensional
iso-Delaunay domains for \(n=2\) and the first ten discriminants, and for
\(n=3\) over the Gaussian and the Eisenstein integers, with the running
times of the enumeration.  For \(n=3\) over \(\ZZ[i]\), the
computation of \(K_3(\ZZ[i])\) as the group of all the elements preserving
\(T\) gives the same \(103\) domains.

\begin{table}[ht]
\caption{Number of inequivalent full-dimensional iso-Delaunay domains of
Hermitian forms over the ring of integers of \(\QQ(\sqrt{d})\), and the
wall-clock time of their enumeration in seconds, on a single core of an
Apple M4 Max.}
\label{tab:tests}
\begin{tabular}{rrrrrr}
\(n\) & \(d\) & \(\GL_n(R)\) & time (s) & \(K_n(R)\) & time (s)\\
\hline
\(2\) & \(-3\) & \(1\) & \(0.06\) & \(1\) & \(0.02\)\\
\(2\) & \(-4\) & \(1\) & \(0.03\) & \(1\) & \(0.03\)\\
\(2\) & \(-7\) & \(16\) & \(0.06\) & \(11\) & \(0.05\)\\
\(2\) & \(-8\) & \(5\) & \(0.04\) & \(5\) & \(0.04\)\\
\(2\) & \(-11\) & \(58\) & \(0.16\) & \(35\) & \(0.10\)\\
\(2\) & \(-15\) & \(127\) & \(0.32\) & \(74\) & \(0.20\)\\
\(2\) & \(-19\) & \(198\) & \(0.52\) & \(112\) & \(0.31\)\\
\(2\) & \(-20\) & \(61\) & \(0.18\) & \(43\) & \(0.14\)\\
\(2\) & \(-23\) & \(343\) & \(0.90\) & \(190\) & \(0.53\)\\
\(2\) & \(-24\) & \(86\) & \(0.26\) & \(61\) & \(0.22\)\\
\(3\) & \(-3\) & \(23413\) & \(1061\) & \(11832\) & \(401\)\\
\(3\) & \(-4\) & \(206\) & \(8.9\) & \(103\) & \(4.9\)\\
\end{tabular}
\end{table}

\section{Finding iso-Delaunay domains with all rays of full rank}\label{sec:search}

The following search is more targeted than full enumeration.  Its purpose is to
find, in a fixed dimension \(n\), a top-dimensional iso-Delaunay domain whose
every extreme ray gives a full-rank Gram matrix.  The search is not
dimension-specific.

\subsection{The objective function}

Let \(C\subset T\) be the closure of an iso-Delaunay domain with irredundant
inequality description.  A dual-description computation returns its extreme
rays
\begin{equation}
  r^{(1)},\ldots,r^{(s)}\in \RR^m .
\end{equation}
Each ray is interpreted as a symmetric matrix
\begin{equation}
  R_i=\sum_{u=1}^{m} r^{(i)}_u B_u .
\end{equation}
The desired property is
\begin{equation}
  \rank(R_i)=n \qquad \text{for every extreme ray } i .
\end{equation}
Since \(C\) is contained in the cone of positive semidefinite matrices, each
\(R_i\) is positive semidefinite, and the property says that every \(R_i\) is
positive definite.  As \(C\) is the conical hull of its extreme rays, it is
then equivalent to \(C\setminus\{0\}\) consisting of positive definite forms,
and it implies, by Remark~\ref{rem:facet_pd}, that every wall of \(C\) is
crossed by a flip into another iso-Delaunay domain.
The search uses the integer objective
\begin{equation}
  \Phi(C)=\sum_{i=1}^{s} (n-\rank(R_i)).
\end{equation}
Thus \(\Phi(C)=0\) exactly when all extreme rays have full rank.  For each
visited domain, the inequalities are recomputed, redundancy is removed by
Clarkson's algorithm, the extreme rays are computed, and the rank defects are
summed.  This makes the objective independent of any redundant wall
description used during adjacency generation.  The dual descriptions are the
dominant cost of the search; the implementation chooses among several dual
description methods adaptively during the run.

\begin{remark}\label{rem:small_n}
For \(T=\Sym_n(\RR)\) with \(2\leq n\leq 5\), no domain has
\(\Phi=0\).  For \(n=5\), the
complete classification of the \(L\)-types
\cite{DutourSikiricGarberSchurmannWaldmann2016} shows that every secondary cone \(C\) decomposes as
\(C=F(C)+\sum_{i=1}^{h}\RR_{+}v_iv_i^{t}\), where the fundamental face
\(F(C)\) is the smallest face of \(C\) containing all its extreme rays of
rank greater than \(1\), and \(\dim C=\dim F(C)+h\).  The fundamental faces
that occur have dimension at most \(5\), so each of the \(222\)
full-dimensional domains, of dimension \(15\), has at least \(10\) extreme
rays of rank \(1\).  For \(n=4\) there are three full-dimensional domains
\cite{Voronoi1908}, with \(10\), \(9\) and \(9\) extreme rays of rank
\(1\), and for \(n=2,3\) the only full-dimensional domain, Voronoi's
principal domain, has all its extreme rays of rank \(1\).
\end{remark}

\begin{algorithm}
\KwData{An iso-Delaunay domain \(C\) with Delaunay tessellation \(D\)}
\KwResult{The rank-defect score \(\Phi(C)\)}
Compute the wall inequalities of \(D\) by Algorithm~\ref{Algo_WallInequalities}.\\
Remove redundant inequalities by Clarkson's algorithm.\\
Compute the extreme rays \(r^{(1)},\ldots,r^{(s)}\) of the resulting cone.\\
\(\Phi\leftarrow 0\).\\
\For{\(i=1,\ldots,s\)}{
  \(R_i\leftarrow\sum_{u=1}^m r^{(i)}_u B_u\).\\
  \(\Phi\leftarrow \Phi+(n-\rank(R_i))\).
}
\KwRet{\(\Phi\)}
\caption{Rank-defect objective}
\label{Algo_RankDefect}
\end{algorithm}

\subsection{Greedy descent with random escapes}

The search starts from a generic iso-Delaunay domain obtained by
Algorithm~\ref{Algo_InitialIsoDelaunay}.  The strategy is the same one used
in Frank Vallentin's PhD thesis \cite{VallentinPhD}: move greedily in the
graph of adjacent \(L\)-types when the objective improves, and use random walks
to leave local minima.  In that thesis this strategy was used to find record
lattice coverings in dimension \(6\).

The neighbours of a domain are taken from
Algorithm~\ref{Algo_AdjacentIsoDelaunay}, that is, one neighbour for each
orbit of flippable walls under the stabilizer of the domain.  This is enough
for the greedy step, because \(\Phi\) is invariant under the arithmetic group
and two walls in the same orbit lead to equivalent neighbours.  For the random
walk it means that each step chooses uniformly among the orbits of flippable
walls, which is not the same distribution as choosing uniformly among the
walls themselves.

\begin{algorithm}
\KwData{An \(n\)-dimensional \(T\)-space, a random-walk length
\(N_{\rm walk}\), and an iteration bound \(N_{\rm iter}\)}
\KwResult{A domain \(C\) with \(\Phi(C)=0\), if one is found within the search
budget}
\(C\leftarrow\) result of Algorithm~\ref{Algo_InitialIsoDelaunay}.\\
\(\phi\leftarrow\Phi(C)\), computed by Algorithm~\ref{Algo_RankDefect}.\\
\For{\(t=1,\ldots,N_{\rm iter}\)}{
  \If{\(\phi=0\)}{
    \KwRet{\(C\)}
  }
  \({\mathcal N}\leftarrow\) adjacent domains of \(C\) by
  Algorithm~\ref{Algo_AdjacentIsoDelaunay}.\\
  compute \(\Phi(C')\) for all \(C'\in{\mathcal N}\).\\
  \(\phi_{\min}\leftarrow \min\{\Phi(C'):C'\in{\mathcal N}\}\).\\
  \eIf{\(\phi_{\min}<\phi\)}{
    choose uniformly a domain \(C'\in{\mathcal N}\) with
    \(\Phi(C')=\phi_{\min}\).\\
    \(C\leftarrow C'\), \(\phi\leftarrow\phi_{\min}\).\\
  }{
    \For{\(j=1,\ldots,N_{\rm walk}\)}{
      choose uniformly an orbit of flippable walls of \(C\) and replace
      \(C\) by the domain across a wall of that orbit.
    }
    recompute \(\phi=\Phi(C)\).
  }
}
\KwRet{\bf fail}
\caption{Search for an iso-Delaunay domain with full-rank rays}
\label{Algo_FullRankSearch}
\end{algorithm}

The output condition is exactly \(\Phi(C)=0\).  In this case every extreme ray
of the iso-Delaunay domain has full rank.

\subsection{Search parameters}

The search is controlled by the following parameters:
\begin{itemize}[leftmargin=2em]
  \item the length of the random escape walk after a local minimum;
  \item the cap on the number of outer iterations.
\end{itemize}

The iteration cap is part of the mathematical design of the search, not only a
safety guard.  In some dimensions there is no domain with \(\Phi=0\), as
Remark~\ref{rem:small_n} shows, so an
unconditional search for a zero would not terminate.  The search exploits the
adjacency graph of iso-Delaunay domains until such a domain is found or the
chosen computational budget is exhausted.

\section{Iso-Delaunay domains in dimension 6 with full-rank rays}
\label{sec:dim6}

We ran Algorithm~\ref{Algo_FullRankSearch} for \(T=\Sym_6(\RR)\), the
classical case of Voronoi's second reduction, where the iso-Delaunay domains
are the \(L\)-type domains.  Here \(m=21\), and the basis \(B_1,\ldots,B_{21}\)
consists of the matrices \(E_{ii}\) and \(E_{ij}+E_{ji}\) for \(i<j\), in the
order \((1,1),(1,2),\ldots,(1,6),(2,2),\ldots,(6,6)\), so that \(q_{ij}\) is
the \((i,j)\) entry of \(Q(q)\).
Each full-dimensional \(L\)-type domain determines a combinatorial type of
primitive parallelohedra \cite{Voronoi1908}.  In dimension \(6\), Baburin
and Engel found \(567\,613\,632\) of these types without completing the
enumeration \cite{BaburinEngel2013}, so the complete list of \(L\)-type
domains is not known.  Our search does not attempt it: it looks
only for the domains all of whose extreme rays are positive definite.
The search was run with \(N_{\rm walk}=50\) and \(N_{\rm iter}=200\).

\begin{theorem}\label{thm:dim6}
There exist \(21\)-dimensional \(L\)-type domains of positive definite
quadratic forms in six variables all of whose extreme rays are positive
definite forms.  The search found \(1472\) of them, pairwise inequivalent
under \(\GL_6(\ZZ)\).  Their number of facets ranges from \(24\) to \(62\),
and their number of extreme rays from \(47\) to \(210010\).
\end{theorem}

\paragraph{The data.}
The search saved \(1472\) Gram matrices.  For each of them we recomputed,
with the programs of \cite{DutourSikiricPolyhedralCommon}, its Delaunay
tessellation, the iso-Delaunay domain containing it, the irredundant facets
of the domain and its extreme rays.  All \(1472\) domains have \(\Phi=0\).

This recomputation has to take the symmetries of the saved form into
account.  The Delaunay tessellation of a form \(Q\) is stored as one Delaunay
polytope per orbit of the stabilizer of \(Q\) in \(\GL_6(\ZZ)\), and the walls
of the other polytopes are the images of the walls of these representatives
under the stabilizer.  The element \(-1\) acts trivially on \(T\), but a
larger stabilizer does not, so the list of walls has to be closed under it
before the redundancy is removed; otherwise the cone obtained is not the
iso-Delaunay domain.  For \(1457\) of the saved forms the stabilizer is
\(\{\pm 1\}\), and for the other \(15\) it has order \(4\).  The
enumeration of Section~\ref{sec:enum} is not concerned: it computes one Delaunay
tessellation, for a form without accidental symmetry, and obtains the other
tessellations by flips, so that its lists of Delaunay polytopes are never
reduced by the stabilizer of a later domain.

The \(1472\) domains are pairwise inequivalent under \(\GL_6(\ZZ)\).  Since
all extreme rays of a domain \(C\) are positive definite, the primitive
integral extreme rays are known, and their sum \(R_C\) is a point in the
interior of \(C\).  The point \(R_C\) is equivariant under \(\GL_6(\ZZ)\), and
the proof of Lemma~\ref{lem:canonical_equivalence} uses only these two
properties of \(p(C)\), so two domains are equivalent if and only if their
points \(R_C\) are.  The \(1472\) forms \(R_C\) have pairwise distinct
canonical forms under \(\GL_6(\ZZ)\), computed with
\cite{DutourSikiricPolyhedralCommon}.

\paragraph{The smallest example.}
The domain with the fewest facets and rays has \(24\) facets and \(47\)
extreme rays.  We give it in the basis of \(\ZZ^6\) in which the Gram matrix
saved by the search is Minkowski reduced, computed with
\cite{DutourSikiricPolyhedralCommon}.  In this basis the saved Gram matrix,
which lies in the interior of the domain, is
\begin{equation}
Q_0=\begin{pmatrix}
 130 &   61 &  -44 &  -36 &  -50 &  -18\\
  61 &  131 &  -36 &   26 &  -62 &   17\\
 -44 &  -36 &  153 &  -55 &  -33 &   67\\
 -36 &   26 &  -55 &  160 &   33 &   34\\
 -50 &  -62 &  -33 &   33 &  176 &  -83\\
 -18 &   17 &   67 &   34 &  -83 &  183
\end{pmatrix},
\end{equation}
the facet inequalities have coefficients in \(\{-2,\ldots,2\}\), and the
extreme rays have coordinates of absolute value at most \(26\).  No integral
form in the interior of the domain has smaller coefficients in this basis:
the linear program minimizing the largest absolute value of a coefficient,
subject to \(a(q)\geq 1\) for all facets \(a\), already has the optimal
value \(183\).
All \(47\) extreme rays are positive definite forms, with determinants
ranging from \(24\) to \(21208743\) for the primitive integral
representatives.  The facets and the extreme rays are listed in
Appendix~\ref{app:example}.

\section*{Data availability}

The \(1472\) domains of Theorem~\ref{thm:dim6} are available on Zenodo
\cite{DutourSikiricZenodo2026}: for each of them a Gram matrix in its
interior and its facets, from which the extreme rays can be recomputed.

\section*{Acknowledgments}

The author thanks Barak Weiss for suggesting the question of the existence of
iso-Delaunay domains all of whose extreme rays have full rank.

\section*{Tool and computational resource disclosure}

This section follows the recommendation of the Leiden Declaration on
Artificial Intelligence and Mathematics \cite{LeidenDeclaration2026}.

\paragraph{Mathematical software.}
The algorithms of Sections~\ref{sec:enum} and~\ref{sec:search} are implemented in the C++ programs of
\cite{DutourSikiricPolyhedralCommon}, with no external library for linear
programming or polyhedral computations: the exact simplex method and
Clarkson's redundancy removal are implemented there.  The dual description
is computed in \cite{DutourSikiricPolyhedralCommon} by using the classical
methods of reverse search \cite{AvisFukuda1992}, Normaliz
\cite{BrunsIchim2010}, double description
\cite{MotzkinRaiffaThompsonThrall1953}, beneath-and-beyond \cite{Joswig2003}
and primal-dual \cite{BremnerFukudaMarzetta1998}, as well as the recursive
adjacency decomposition method \cite{DutourSikiricBirkhoffF4H4}.
The data of Section~\ref{sec:dim6} were processed with Python scripts calling
the programs of \cite{DutourSikiricPolyhedralCommon}, including its
canonical form of positive definite forms under \(\GL_n(\ZZ)\).

\paragraph{Large language models.}
The AI assistant Claude (Claude Opus 5.5, by Anthropic), through the Claude
Code interface, assisted with this version of the manuscript in November
2026: it compared the description of the algorithms with their implementation
in \cite{DutourSikiricPolyhedralCommon} and drafted the resulting revisions,
drafted Section~\ref{sec:dim6} and Appendix~\ref{app:example}, and
recomputed the data of Section~\ref{sec:dim6}, which led to the correction
of the analysis program described there.  The search itself was performed by
the programs of \cite{DutourSikiricPolyhedralCommon}.
The author has checked the mathematical content, the proofs and the
computations, and takes full responsibility for the correctness of the paper
and of its citations.

\appendix
\section{The smallest domain of Theorem~\ref{thm:dim6}}\label{app:example}

\begingroup
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{0.95}
\paragraph{Facets.}
The \(24\) irredundant wall inequalities \(a(q)\geq 0\), one per row, in the
coordinates \(q_{11},q_{12},\ldots,q_{16},q_{22},\ldots,q_{66}\) of Section~\ref{sec:dim6}.

\begin{center}\scriptsize
\begin{tabular}{*{21}{r}}
0 & 0 & 0 & -1 & 0 & 1 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & -1 & 0 & 0 & -1 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & -1 & 1 & 1 & 0 & 0 & 1 & -1 & -1 & 0 & -1 & 0 & 0 & -1 & 1 & 1 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 \\
0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & 1 & 1 & 0 & -1 & 0 & -1 & -1 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & -1 & -1 & 0 & 0 & 0 \\
0 & 0 & 0 & -1 & 1 & 1 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & -1 & 0 \\
0 & 0 & 1 & 0 & 0 & -1 & 0 & -1 & -1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
0 & -1 & 0 & 0 & -1 & 0 & 0 & -1 & 0 & 0 & 0 & 0 & 1 & -2 & -2 & 0 & -1 & -2 & 0 & 2 & 2 \\
0 & 0 & 0 & 0 & -1 & 0 & 0 & 0 & -1 & 1 & 1 & 0 & -1 & 0 & 0 & 0 & -1 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & 0 \\
0 & -1 & 1 & 1 & -1 & -1 & 1 & 0 & -1 & 1 & 0 & 1 & 1 & 0 & -1 & 0 & 0 & 0 & 0 & 0 & 0 \\
0 & 0 & -1 & 0 & 0 & 1 & 0 & 1 & 1 & -1 & -1 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & -1 & -1 & 0 \\
-1 & 1 & -1 & -1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
0 & 1 & 0 & 0 & 1 & 0 & -1 & 0 & 1 & -1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 1 & -1 & -1 & 0 & -1 & -1 & 1 & 1 & 0 & 1 & -1 & -1 & 1 & -1 & -1 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 1 & 0 & -1 & -1 \\
0 & 0 & 0 & 0 & -1 & -1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -1 & -1 & 0 & -1 & 0 & 0 & 0 & 0 \\
0 & -1 & -1 & 0 & -1 & 1 & 0 & 0 & 0 & 0 & -1 & -1 & -1 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 \\
1 & 0 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 1 & 0 & -1 & -1 \\
0 & 1 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 0 & -1 & -1 \\
0 & 0 & -1 & 0 & 0 & 1 & 0 & 0 & -1 & 1 & 0 & -1 & -1 & 0 & 1 & 0 & -1 & 1 & 1 & 1 & 0 \\
0 & -1 & 0 & 1 & -1 & 0 & 0 & -1 & -1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & -1 & -1 & 0 & 0 & 0 \\
-1 & 1 & -1 & -1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\end{tabular}
\end{center}

\paragraph{Extreme rays.}
The \(47\) extreme rays, as primitive integral vectors in the same
coordinates, sorted by increasing determinant of the matrix \(R_i\).  Each
\(R_i\) is positive definite.

\begin{center}\scriptsize
\begin{tabular}{*{21}{r}}
2 & 1 & 0 & -1 & -1 & 0 & 2 & 0 & 0 & -1 & 0 & 2 & -1 & -1 & 1 & 3 & 1 & 0 & 3 & -1 & 2 \\
2 & 1 & 0 & -1 & -1 & 0 & 3 & 0 & 0 & -2 & 1 & 2 & -1 & -1 & 1 & 4 & 1 & 1 & 4 & -2 & 4 \\
3 & 1 & -1 & -1 & -1 & -1 & 3 & -1 & 1 & -1 & 0 & 4 & -2 & -1 & 2 & 5 & 1 & 1 & 4 & -2 & 5 \\
4 & 2 & -2 & -1 & -1 & -1 & 4 & -2 & 1 & -1 & 0 & 5 & -2 & -1 & 2 & 5 & 1 & 1 & 4 & -2 & 5 \\
4 & 2 & -1 & -1 & -2 & 0 & 4 & -1 & 1 & -2 & 1 & 4 & -1 & -1 & 2 & 4 & 1 & 1 & 6 & -3 & 6 \\
4 & 2 & -1 & -1 & -2 & 0 & 4 & -1 & 1 & -2 & 1 & 5 & -2 & -1 & 2 & 5 & 1 & 1 & 6 & -3 & 6 \\
5 & 3 & -1 & -2 & -3 & 0 & 5 & -1 & 0 & -3 & 1 & 4 & -1 & -1 & 2 & 5 & 2 & 1 & 7 & -3 & 6 \\
5 & 3 & -2 & -1 & -2 & -1 & 5 & -2 & 1 & -2 & 0 & 6 & -2 & -1 & 3 & 5 & 1 & 1 & 6 & -3 & 7 \\
4 & 2 & -1 & -1 & -2 & 0 & 5 & -1 & 1 & -3 & 1 & 5 & -2 & -1 & 2 & 6 & 1 & 1 & 7 & -3 & 6 \\
4 & 2 & -1 & -1 & -2 & 0 & 6 & -1 & 2 & -3 & 2 & 6 & -2 & -2 & 3 & 7 & 1 & 2 & 9 & -5 & 9 \\
7 & 4 & -2 & -2 & -4 & 0 & 7 & -2 & 1 & -4 & 1 & 7 & -2 & -1 & 3 & 7 & 2 & 1 & 10 & -4 & 8 \\
7 & 4 & -2 & -2 & -4 & 0 & 8 & -2 & 2 & -4 & 2 & 8 & -2 & -2 & 4 & 8 & 2 & 2 & 12 & -6 & 11 \\
6 & 3 & -1 & -2 & -3 & 0 & 8 & -1 & 2 & -4 & 2 & 7 & -3 & -2 & 3 & 10 & 2 & 2 & 11 & -5 & 10 \\
8 & 4 & -2 & -2 & -4 & 0 & 8 & -2 & 2 & -4 & 2 & 8 & -2 & -2 & 4 & 8 & 2 & 2 & 12 & -6 & 11 \\
8 & 4 & -3 & -2 & -3 & -1 & 8 & -2 & 1 & -4 & 1 & 9 & -3 & -2 & 4 & 9 & 2 & 2 & 10 & -5 & 11 \\
8 & 4 & -3 & -2 & -3 & -1 & 8 & -2 & 1 & -4 & 1 & 9 & -3 & -2 & 4 & 9 & 2 & 2 & 11 & -5 & 11 \\
8 & 4 & -3 & -2 & -3 & -1 & 9 & -3 & 2 & -4 & 1 & 10 & -4 & -2 & 4 & 10 & 2 & 2 & 11 & -5 & 11 \\
9 & 5 & -2 & -3 & -5 & 0 & 10 & -2 & 2 & -5 & 2 & 9 & -3 & -2 & 4 & 11 & 3 & 2 & 14 & -6 & 12 \\
10 & 5 & -2 & -3 & -5 & 0 & 10 & -2 & 2 & -5 & 2 & 9 & -3 & -2 & 4 & 11 & 3 & 2 & 14 & -6 & 12 \\
10 & 4 & -4 & -3 & -3 & -2 & 9 & -3 & 2 & -4 & 1 & 12 & -4 & -2 & 5 & 12 & 2 & 3 & 11 & -5 & 13 \\
9 & 4 & -3 & -2 & -3 & -1 & 10 & -3 & 3 & -4 & 2 & 11 & -4 & -3 & 5 & 12 & 2 & 3 & 13 & -7 & 14 \\
10 & 4 & -4 & -3 & -3 & -2 & 9 & -3 & 2 & -4 & 1 & 12 & -4 & -2 & 5 & 12 & 2 & 3 & 12 & -6 & 14 \\
11 & 5 & -4 & -3 & -4 & -2 & 10 & -3 & 2 & -5 & 1 & 12 & -4 & -2 & 5 & 12 & 2 & 3 & 13 & -6 & 14 \\
10 & 5 & -3 & -2 & -4 & -1 & 11 & -3 & 3 & -5 & 2 & 12 & -4 & -3 & 6 & 12 & 2 & 3 & 15 & -8 & 16 \\
11 & 5 & -4 & -3 & -4 & -2 & 11 & -3 & 2 & -5 & 1 & 13 & -5 & -3 & 6 & 13 & 3 & 2 & 15 & -7 & 15 \\
11 & 5 & -4 & -3 & -4 & -2 & 10 & -3 & 2 & -5 & 1 & 14 & -5 & -3 & 6 & 14 & 3 & 3 & 15 & -7 & 16 \\
11 & 5 & -4 & -3 & -4 & -2 & 11 & -3 & 2 & -5 & 1 & 14 & -5 & -3 & 6 & 14 & 3 & 3 & 15 & -7 & 16 \\
11 & 5 & -3 & -3 & -4 & -1 & 12 & -3 & 3 & -5 & 2 & 12 & -5 & -3 & 5 & 15 & 3 & 3 & 15 & -7 & 15 \\
12 & 6 & -3 & -3 & -5 & -1 & 13 & -3 & 3 & -6 & 2 & 13 & -5 & -3 & 6 & 15 & 3 & 3 & 17 & -8 & 17 \\
13 & 6 & -4 & -3 & -5 & -1 & 14 & -3 & 3 & -7 & 3 & 15 & -5 & -4 & 7 & 16 & 3 & 4 & 19 & -10 & 20 \\
13 & 6 & -4 & -3 & -5 & -1 & 14 & -3 & 3 & -7 & 3 & 15 & -5 & -4 & 7 & 16 & 3 & 4 & 20 & -10 & 20 \\
13 & 6 & -4 & -3 & -5 & -1 & 15 & -4 & 4 & -7 & 3 & 16 & -6 & -4 & 7 & 17 & 3 & 4 & 20 & -10 & 20 \\
15 & 7 & -4 & -4 & -6 & -1 & 16 & -3 & 3 & -8 & 3 & 16 & -6 & -4 & 7 & 19 & 4 & 4 & 21 & -10 & 21 \\
15 & 6 & -5 & -4 & -5 & -2 & 15 & -4 & 4 & -7 & 3 & 18 & -6 & -4 & 8 & 19 & 3 & 5 & 20 & -10 & 22 \\
15 & 7 & -4 & -4 & -6 & -1 & 16 & -3 & 3 & -8 & 3 & 16 & -6 & -4 & 7 & 19 & 4 & 4 & 22 & -10 & 21 \\
15 & 6 & -5 & -4 & -5 & -2 & 15 & -4 & 4 & -7 & 3 & 18 & -6 & -4 & 8 & 19 & 3 & 5 & 21 & -11 & 23 \\
15 & 7 & -4 & -4 & -6 & -1 & 17 & -4 & 4 & -8 & 3 & 17 & -7 & -4 & 7 & 20 & 4 & 4 & 22 & -10 & 21 \\
16 & 7 & -5 & -4 & -6 & -2 & 16 & -4 & 4 & -8 & 3 & 18 & -6 & -4 & 8 & 19 & 3 & 5 & 22 & -11 & 23 \\
16 & 7 & -5 & -4 & -6 & -2 & 17 & -4 & 4 & -8 & 3 & 19 & -7 & -5 & 9 & 20 & 4 & 4 & 24 & -12 & 24 \\
16 & 7 & -5 & -4 & -6 & -2 & 16 & -4 & 4 & -8 & 3 & 20 & -7 & -5 & 9 & 21 & 4 & 5 & 24 & -12 & 25 \\
17 & 7 & -5 & -5 & -6 & -2 & 17 & -4 & 4 & -8 & 3 & 19 & -7 & -4 & 8 & 22 & 4 & 5 & 22 & -10 & 23 \\
16 & 7 & -5 & -4 & -6 & -2 & 17 & -4 & 4 & -8 & 3 & 20 & -7 & -5 & 9 & 21 & 4 & 5 & 24 & -12 & 25 \\
17 & 7 & -5 & -5 & -6 & -2 & 17 & -4 & 4 & -8 & 3 & 19 & -7 & -4 & 8 & 22 & 4 & 5 & 23 & -11 & 24 \\
18 & 8 & -5 & -5 & -7 & -2 & 18 & -4 & 4 & -9 & 3 & 19 & -7 & -4 & 8 & 22 & 4 & 5 & 24 & -11 & 24 \\
18 & 8 & -5 & -5 & -7 & -2 & 19 & -4 & 4 & -9 & 3 & 20 & -8 & -5 & 9 & 23 & 5 & 4 & 26 & -12 & 25 \\
18 & 8 & -5 & -5 & -7 & -2 & 18 & -4 & 4 & -9 & 3 & 21 & -8 & -5 & 9 & 24 & 5 & 5 & 26 & -12 & 26 \\
18 & 8 & -5 & -5 & -7 & -2 & 19 & -4 & 4 & -9 & 3 & 21 & -8 & -5 & 9 & 24 & 5 & 5 & 26 & -12 & 26 \\
\end{tabular}
\end{center}
\endgroup


\begin{thebibliography}{10}

\bibitem{LeidenDeclaration2026}
Leiden declaration on artificial intelligence and mathematics, June 2026.
\newblock Endorsed by the International Mathematical Union.
  \url{https://leidendeclaration.ai/}.

\bibitem{AvisFukuda1992}
David Avis and Komei Fukuda.
\newblock A pivoting algorithm for convex hulls and vertex enumeration of
  arrangements and polyhedra.
\newblock {\em Discrete \& Computational Geometry}, 8:295--313, 1992.

\bibitem{BaburinEngel2013}
Igor~A. Baburin and Peter Engel.
\newblock On the enumeration of the combinatorial types of primitive
  parallelohedra in {$E^d$}, $2 \leq d \leq 6$.
\newblock {\em Acta Crystallographica Section A: Foundations of
  Crystallography}, 69(5):510--516, 2013.

\bibitem{BremnerFukudaMarzetta1998}
David Bremner, Komei Fukuda, and Ambros Marzetta.
\newblock Primal-dual methods for vertex and facet enumeration.
\newblock {\em Discrete \& Computational Geometry}, 20:333--357, 1998.

\bibitem{BrunsIchim2010}
Winfried Bruns and Bogdan Ichim.
\newblock Normaliz: algorithms for affine monoids and rational cones.
\newblock {\em Journal of Algebra}, 324(5):1098--1113, 2010.

\bibitem{Clarkson1994}
Kenneth~L. Clarkson.
\newblock More output-sensitive geometric algorithms.
\newblock In {\em Proceedings of the 35th Annual Symposium on Foundations of
  Computer Science}, pages 695--702. IEEE Computer Society, 1994.

\bibitem{DezaLaurent1997}
Michel Deza and Monique Laurent.
\newblock {\em Geometry of Cuts and Metrics}, volume~15 of {\em Algorithms and
  Combinatorics}.
\newblock Springer, Berlin, 1997.

\bibitem{DutourVallentin2005}
Mathieu Dutour and Frank Vallentin.
\newblock Some six-dimensional rigid forms.
\newblock In H.~Syta, A.~Yurachivsky, and P.~Engel, editors, {\em Voronoi's
  Impact on Modern Science, Book 3}, volume~55 of {\em Proceedings of the
  Institute of Mathematics of the National Academy of Sciences of Ukraine},
  pages 102--108. Kiev, 2005.
\newblock Preprint at \url{https://arxiv.org/abs/math/0401191}.

\bibitem{DutourSikiricGAPpolyhedral}
Mathieu Dutour~Sikiri{\'c}.
\newblock polyhedral, a {GAP} package.
\newblock \url{https://github.com/MathieuDutSik/GAPpackages}.

\bibitem{DutourSikiricPolyhedralCommon}
Mathieu Dutour~Sikiri{\'c}.
\newblock Polytopes, lattices and quadratic forms programs.
\newblock GitHub repository.
\newblock Version of 19 November 2026,
  \url{https://github.com/MathieuDutSik/polyhedral_common}.

\bibitem{DutourSikiricBirkhoffF4H4}
Mathieu Dutour~Sikiri{\'c}.
\newblock The {Birkhoff} polytope of the groups {$F_4$} and {$H_4$}.
\newblock In Tomislav Do{\v{s}}li{\'c}, Snje{\v{z}}ana Majstorovi{\'c}, and
  Luka Podrug, editors, {\em Proceedings of the 4th Croatian Combinatorial
  Days}, pages 21--26, 2023.
\newblock Preprint at \url{https://arxiv.org/abs/2212.08452}.

\bibitem{DutourSikiricZenodo2026}
Mathieu Dutour~Sikiri{\'c}.
\newblock List of {G}ram matrices in the interior of iso-{D}elaunay of rank 6
  whose extreme rays are of full rank.
\newblock Zenodo, 2026.
\newblock \url{https://doi.org/10.5281/zenodo.24377749}.

\bibitem{DutourSikiricGanglGunnellsHankeSchurmannYasaki2016}
Mathieu Dutour~Sikiri{\'c}, Herbert Gangl, Paul~E. Gunnells, Jonathan Hanke,
  Achill Sch{\"u}rmann, and Dan Yasaki.
\newblock On the cohomology of linear groups over imaginary quadratic fields.
\newblock {\em Journal of Pure and Applied Algebra}, 220(7):2564--2589, 2016.

\bibitem{DutourSikiricGarberSchurmannWaldmann2016}
Mathieu Dutour~Sikiri{\'c}, Alexey Garber, Achill Sch{\"u}rmann, and Clara
  Waldmann.
\newblock The complete classification of five-dimensional {Dirichlet--Voronoi}
  polyhedra of translational lattices.
\newblock {\em Acta Crystallographica Section A: Foundations and Advances},
  72(6):673--683, 2016.

\bibitem{DutourSikiricGrishukhin2007}
Mathieu Dutour~Sikiri{\'c} and Viatcheslav Grishukhin.
\newblock How to compute the rank of a {Delaunay} polytope.
\newblock {\em European Journal of Combinatorics}, 28(3):762--773, 2007.
\newblock \url{https://arxiv.org/abs/math/0512193}.

\bibitem{DutourSikiriSchurmannVallentin2008}
Mathieu Dutour~Sikiri{\'c}, Achill Sch{\"u}rmann, and Frank Vallentin.
\newblock A generalization of {Voronoi}'s reduction theory and its application.
\newblock {\em Duke Mathematical Journal}, 142(1):127--164, 2008.

\bibitem{Joswig2003}
Michael Joswig.
\newblock Beneath-and-beyond revisited.
\newblock In Michael Joswig and Nobuki Takayama, editors, {\em Algebra,
  Geometry, and Software Systems}, pages 1--21. Springer, 2003.

\bibitem{Miebach2025}
Sebastian Miebach.
\newblock Sphere coverings of {E}isenstein, {G}aussian and {H}urwitzian
  lattices.
\newblock Master's thesis, University of Cologne, 2025.
\newblock Master's thesis, supervised by Frank Vallentin.

\bibitem{MotzkinRaiffaThompsonThrall1953}
Theodore~S. Motzkin, Howard Raiffa, Gerald~L. Thompson, and Robert~M. Thrall.
\newblock The double description method.
\newblock In {\em Contributions to the Theory of Games II}, volume~28 of {\em
  Annals of Mathematics Studies}, pages 51--73. Princeton University Press,
  1953.

\bibitem{PleskenSouvignier1997}
Wilhelm Plesken and Bernd Souvignier.
\newblock Computing isometries of lattices.
\newblock {\em Journal of Symbolic Computation}, 24(3--4):327--334, 1997.

\bibitem{Schuermann2009}
Achill Sch{\"u}rmann.
\newblock Enumerating perfect forms.
\newblock In {\em Quadratic Forms---Algebra, Arithmetic, and Geometry}, volume
  493 of {\em Contemporary Mathematics}, pages 359--377. American Mathematical
  Society, Providence, RI, 2009.
\newblock \url{https://arxiv.org/abs/0901.1587}.

\bibitem{SchurmannVallentinSCC}
Achill Sch{\"u}rmann and Frank Vallentin.
\newblock scc (secondary cone cruiser).
\newblock Computer program.

\bibitem{VallentinPhD}
Frank Vallentin.
\newblock {\em Sphere Coverings, Lattices, and Tilings (in Low Dimensions)}.
\newblock PhD thesis, Technische Universit{\"a}t M{\"u}nchen, 2003.
\newblock \url{https://mediatum.ub.tum.de/doc/602017/file.pdf}.

\bibitem{Voronoi1908}
Georges Vorono{\"i}.
\newblock Nouvelles applications des param{\`e}tres continus {\`a} la
  th{\'e}orie des formes quadratiques. deuxi{\`e}me m{\'e}moire: Recherches sur
  les parall{\'e}lo{\`e}dres primitifs.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  134:198--287, 1908.

\end{thebibliography}
\end{document}